\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx}
\usepackage{tikz}
\usepackage{booktabs,array}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\hypersetup{
  pdftitle={Boundary compatibility of the critical Gr--OG shift, and exact finite atlases},
  pdfauthor={Adam Guetz},
  pdfsubject={Boundary compatibility and exact finite atlases for the critical Gr--OG shift of loopless positroid cells},
  pdfkeywords={critical varieties, orthogonal Grassmannians, compactification, finite atlases, positroids}
}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Meas}{Meas}
\DeclareMathOperator{\Crit}{Crit}

\DeclareMathOperator{\Hess}{Hess}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Thef}{\Theta_f^{>0}}
\newcommand{\Theadm}{\Theta_f^{\mathrm{adm}}}
\newcommand{\Critf}{\Crit_f^{>0}}
\newcommand{\ba}{\bar f}
\newcommand{\PaperDOI}{\href{https://doi.org/10.5281/zenodo.21664357}{\nolinkurl{10.5281/zenodo.21664357}}}
\newcommand{\CLHDOI}{\href{https://doi.org/10.5281/zenodo.25139932}{\nolinkurl{10.5281/zenodo.25139932}}}
\newcommand{\CertDOI}{\href{https://doi.org/10.5281/zenodo.25234887}{\nolinkurl{10.5281/zenodo.25234887}}}
\newcommand{\CertSHA}{\texttt{90bb1c86\allowbreak{}a8e1c916\allowbreak{}aed3a5cf\allowbreak{}
972444da\allowbreak{}fe26ac78\allowbreak{}981e61b8\allowbreak{}
a63c2e0b\allowbreak{}3a244737}}

\title{Boundary compatibility of the critical Gr--OG shift,\\
and exact finite atlases}
\author{Adam Guetz\thanks{Learned Response Labs. External-review preprint;
the headline results are proof candidates pending human mathematical review.
See ``A note on process'' at the end of this document.}}
\date{December 25, 2026}

\begin{document}
\maketitle

\begin{abstract}
This supplement develops the boundary and quantitative consequences of the convex-gradient homeomorphism
theorem of the companion paper \cite{GuetzGradient}, which presents a proof candidate, pending external
review, for Conjecture~4.3 of \cite{Galashin} for every loopless bounded affine permutation $f$;
granting it, Proposition~8.9 of \cite{Galashin} becomes unconditional: there is a constructive
homeomorphism
$\mathcal H_f:\Crit_f^{>0}\to\widehat\Crit_{f^\downarrow}^{>0}$ in every rank.

We show three things about the closure of that map. First, the componentwise affine-poset cyclohedron
$\mathcal C_f$ carries a canonical compatible pair of source and shifted limits whose image is exactly the
closure of $\operatorname{Graph}(\mathcal H_f)$; the pair descends to a continuous map on a closed face
precisely when source fibers refine target fibers, and no boundary point has the source value of an
interior point. For every top cell the condition holds globally, giving a homeomorphism of compactified
critical loci through the hypersimplex model of \cite{GalashinTNN}. Whether it holds on every open
proper-tubing stratum of a non-top cell is left as a conjecture; we explain why a fixed-kernel convexity
argument does not settle it. Second, at the exact finite tier, fiber refinement holds on the full
compactification of every connected loopless non-top cell at $n=5$, and on the full one-skeleton of
every connected loopless cell at $n=6$. Third, on the dense
cyclic five-cell we determine the sharp \emph{partition-independent} full-Hessian convexity modulus on the
entire angular-margin simplex, together with its equality configurations.

The results of Sections~\ref{sec:finite-atlas} and~\ref{sec:dense-five-modulus} are exact
\emph{computer-assisted} theorems: they are proved by finite enumeration and exact symbolic certificates
rather than by uniform argument, and the corresponding archives are cited at the point of use. Nothing in
this supplement is used in the proof of the homeomorphism theorem of \cite{GuetzGradient}, which is
entirely symbolic.
\end{abstract}

\section{Introduction and statements}\label{sec:intro}

Throughout, $f$ is a loopless bounded affine permutation of rank $k$ on $[n]$ with induced permutation
$\ba$, $G_f^{\,x}$ is its crossing graph with $c_f$ connected components, $\Theadm$ is the ambient
admissible angle chamber, and $\Thef\subseteq\Theadm$ is Galashin's gauge slice; we follow the conventions
of \cite[\S1,\S4,\S5]{Galashin} and of \cite{GuetzGradient} without further comment. We write
$g=f^\downarrow$ for Galashin's shift, $f^\downarrow(p)=f(p-1)$.

\subsection*{Imported results}

Two results of the companion paper are used as black boxes.

\begin{theorem}[{\cite[Thm.~1]{GuetzGradient}}]\label{thm:imported-homeo}
For every loopless $f$, the critical measurement map $\Meas_f\colon\Thef\to\Critf$ is a homeomorphism,
with constructive inverse $\Meas_f^{-1}=G_f^{-1}\circ R_f$. Here $R_f$ reads off logarithmic twisted
Grassmann-necklace coordinates, $G_f=\nabla\Psi_f$ with $\Psi_f(\theta)=\sum_e L(\delta_e(\theta))$ and
$L'(u)=\log\sin u$, and the sum is over the directed edges $e=(p,q)$ of $G_f^{\,x}$ with
$\delta_e=\theta_q-\theta_p+\pi\cdot\mathbf 1[p>q]\in(0,\pi)$.
\end{theorem}

The Hessian of that potential,
\begin{equation}\label{eq:hessian}
   H_f(\theta)=\Hess\Psi_f=B\operatorname{diag}\bigl(\cot\delta_e(\theta)\bigr)B^{\mathsf T},
\end{equation}
with $B$ the directed vertex--edge incidence matrix of $G_f^{\,x}$, is positive semidefinite with kernel
exactly the crossing-component shifts \cite[Prop.~14]{GuetzGradient}. Its proof runs through two
combinatorial facts we also use below: the row-difference identity $P_fDM_N=B$
\cite[Prop.~5]{GuetzGradient}, and the winding-one partition of the directed crossing edges
\cite[Prop.~12]{GuetzGradient}, together with the cotangent cycle inequality
\cite[Lem.~13]{GuetzGradient}.

\begin{corollary}[{\cite[Cor.~26]{GuetzGradient}}]\label{cor:imported-shift}
For every loopless $f$ there is a constructive homeomorphism (written $\Phi_f$ there)
$\mathcal H_f:\Crit_f^{>0}\to\widehat\Crit_{g}^{>0}$,
$\mathcal H_f(X)=\widehat\Meas_{g}(G_f^{-1}(R_f(X)))$. For any matching $\tau$ on $[2N]$,
$(f_\tau^{\mathrm{elec}})^\downarrow=f_\tau^{\mathrm{Ising}}$, and restriction to the $\tau$-isotropic
chamber identifies the critical electrical and critical Ising loci of the same generalized region.
\end{corollary}

\subsection*{Results of this supplement}

\begin{theorem}[Boundary graph, descent criterion, and top-cell extension]\label{thm:boundary-main}
Let $f$ be loopless, $g=f^\downarrow$, and let $\mathcal C_f$ be the componentwise affine-poset
cyclohedron compactifying the common ordinary-$f$ and dual-$g$ angle chamber.  The map
\[
\overline\Gamma_f:\mathcal C_f\longrightarrow
 \Crit_f^{\ge0}\times\widehat\Crit_g^{\ge0},\qquad
 \xi\longmapsto
 \bigl(\overline\Meas_f(\xi),\overline{\widehat\Meas}_g(\xi)\bigr)
\]
has image equal to the closure of the graph of $\mathcal H_f$.  In particular, it gives a canonical
compatible pair of limits on every face.  No boundary point of $\mathcal C_f$ has the same source value $\overline\Meas_f$ as a point of the open
chamber.

This pair descends to a continuous map on a closed face $K\subseteq\mathcal C_f$ if and only if
\begin{equation}\label{eq:fiber-refinement}
 \overline\Meas_f(\xi)=\overline\Meas_f(\xi')
 \quad\Longrightarrow\quad
 \overline{\widehat\Meas}_g(\xi)=\overline{\widehat\Meas}_g(\xi')
 \qquad(\xi,\xi'\in K).
\end{equation}
For the top cell $f=f_{k,n}$, $2\le k\le n-1$, this condition holds on all of $\mathcal C_f$, and
$\mathcal H_f$ extends to a homeomorphism
\[
 \overline{\mathcal H}_{k,n}:\Crit_{k,n}^{\ge0}
 \xrightarrow{\ \sim\ }\widehat\Crit_{k-1,n}^{\ge0}.
\]
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=stealth,auto]
 \node (C) at (0,0) {$\mathcal C_f$};
 \node (F) at (-3.4,-2) {$\Crit_f^{\ge0}$};
 \node (G) at (3.4,-2) {$\widehat\Crit_g^{\ge0}$};
 \draw[->] (C) to node[swap] {$\overline\Meas_f$} (F);
 \draw[->] (C) to node {$\overline{\widehat\Meas}_g$} (G);
 \draw[->,dashed] (F) to node[swap] {\small defined exactly when \eqref{eq:fiber-refinement} holds} (G);
\end{tikzpicture}
\caption{The ordinary and shifted-dual compactified measurements share the source $\mathcal C_f$, and
together they give the closure of the graph of $\mathcal H_f$. The dashed map on the whole image exists and is continuous exactly when
\eqref{eq:fiber-refinement} holds for $K=\mathcal C_f$. For a closed face $K$,
the same criterion on $K$ gives descent to $\overline\Meas_f(K)$. This holds for top cells (Theorem~\ref{thm:boundary-main}) and for
connected non-top cells at $n=5$ (Theorem~\ref{thm:finite-atlas}); on open non-top strata in general it
is Conjecture~\ref{conj:open-strata}.}
\label{fig:bfa-refinement}
\end{figure}

Theorem~\ref{thm:boundary-main} is proved in Section~\ref{sec:boundary-shift} and is entirely symbolic.
Fiber refinement on non-top cells is not covered by it.  Section~\ref{sec:multitube} states the open-strata
part as Conjecture~\ref{conj:open-strata} and gives two examples showing why a fixed-kernel convexity
argument does not prove it.  The next statement is finite and exact rather than uniform.

\begin{theorem}[Exact finite atlases]\label{thm:finite-atlas}
Condition~\eqref{eq:fiber-refinement} holds on the full compactification $\mathcal C_f$ for every
connected loopless non-top bounded affine permutation with $n=5$
\textup{(Proposition~\ref{prop:finite-n5-compactification})}. For every connected loopless cell with
$n=6$ it holds on the one-skeleton of $\mathcal C_f$; moreover every source collision class of vertices
is connected in the source-equal flip graph, and every connecting one-face is constant on both source and
paired target \textup{(Proposition~\ref{prop:finite-n6-vertices})}.
\end{theorem}

\begin{remark}[Computer-assisted status of Theorem~\ref{thm:finite-atlas}]\label{rem:finite-certificate}
Both propositions are exact finite theorems, proved by exhaustive enumeration with exact symbolic
certificates and exact real root isolation; no uniform argument in $n$ is claimed.
Appendix~\ref{app:archive} describes the certificate archive.
\end{remark}

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}>{\raggedright}p{2.9cm}>{\raggedright}p{3.2cm}>{\raggedright}p{4.9cm}>{\raggedright\arraybackslash}p{3.6cm}@{}}
\toprule
Cells & Scope & Established & Open\\
\midrule
Top cells, all $n$ & full compactification & homeomorphic extension; symbolic (Theorem~\ref{thm:boundary-main}) & ---\\
Loopless cells, all $n$ & closed graph and criterion~\eqref{eq:fiber-refinement} & symbolic (Theorem~\ref{thm:boundary-main}) & descent on open non-top strata (Conjecture~\ref{conj:open-strata})\\
Connected non-top, $n=5$ & full compactification & exact finite: $10$ cells, $5{,}670$ open boundary faces (Proposition~\ref{prop:finite-n5-compactification}) & a uniform statement in $n$\\
Connected, $n=6$ & one-skeleton & exact finite: $74$ cells, $40{,}416$ vertices, $101{,}040$ edges (Proposition~\ref{prop:finite-n6-vertices}) & faces of dimension $\ge2$\\
Dense cyclic cell, $n=5$ & Hessian on $\Delta_\eta$ & sharp modulus $\mu_5^\star(\eta)$; exact (Theorem~\ref{thm:dense-five-modulus}) & other cells and other $n$\\
\bottomrule
\end{tabular}
\caption{What this supplement proves symbolically, what it establishes by exact finite computation, and
what remains open.}
\label{tab:bfa-scope}
\end{table}

Section~\ref{sec:dense-five-modulus} is independent of Sections~\ref{sec:boundary-shift}
and~\ref{sec:finite-atlas}. It sharpens the convexity of \eqref{eq:hessian} itself on one cell. The companion paper bounds $H_f$ below
by a minimum over the cycles of one chosen winding-one partition \cite[Cor.~20]{GuetzGradient}, and by
the constant $\tfrac13\tan\eta$ for every crossing graph \cite[Cor.~23]{GuetzGradient}.
Theorem~\ref{thm:dense-five-modulus} optimizes the entire Hessian at once for the dense cyclic five-cell;
its constant is partition-independent and sharp on that cell.

\section{Boundary compatibility of the shift}\label{sec:boundary-shift}

We distinguish two assertions which are easy to conflate.  A boundary point of the angle
compactification always determines a compatible \emph{pair} of source and shifted limits.  For that pair
to define a map on the critical closure, the shifted limit must additionally be constant on every fiber
of the source compactified measurement.  The first assertion holds uniformly.  The second is proved here
for top cells; for non-top cells it is proved at $n=5$ in Section~\ref{sec:finite-atlas}, and on open
proper-tubing strata in general it is Conjecture~\ref{conj:open-strata}.

\subsection{A common compactification and the closed graph}

Put $g=f^\downarrow$.  Galashin observes that a reduced strand diagram of $f$ is the dual reduced strand
diagram of $g$; ordinary $f$-admissibility is therefore equivalent to dual $g$-admissibility
\cite[\S8.4]{Galashin}.  Their affine crossing relations $p\prec q\prec p+n$ define the same affine
poset.  Applying the construction componentwise when the crossing graph is disconnected, write
$\mathcal C_f$ for the resulting product of affine-poset cyclohedra.

Theorem~4.1 of \cite{GalashinTNN} extends the ordinary measurement continuously to
\[
 \overline\Meas_f:\mathcal C_f\longrightarrow\Crit_f^{\ge0}.
\]
There is a dual version on the same source.  Indeed, Proposition~3.4 of \cite{Galashin} writes a dual
measurement as the alternating orthogonal complement of an ordinary measurement after relabeling by the
dual bounded affine permutation.  The relabeling is an isomorphism of affine posets, so Theorem~4.1 of
\cite{GalashinTNN} gives
\[
 \overline{\widehat\Meas}_g:\mathcal C_f\longrightarrow\widehat\Crit_g^{\ge0}.
\]

This common extension also has a direct network interpretation.  Choose a black-trivalent
$G\in\mathcal G_{\mathrm{red}}(f)$.  Galashin's Proposition~8.3 produces a white-trivalent
$G^\downarrow\in\mathcal G_{\mathrm{red}}(g)$ and an edge bijection $e\mapsto e^\downarrow$.
Equation~(8.1) copies every interior edge weight and inverts every boundary edge weight.  Critical
boundary weights on $G$ are normalized to $1$, so the latter inversion is harmless.  If
$\theta^{(m)}\to\xi\in\mathcal C_f$, Lemma~3.10 of \cite{GalashinTNN} supplies the projective limits of
the incident weights at every black vertex.  The corresponding gauges are precisely the allowed gauges
at the paired white vertices of $G^\downarrow$.  Hence the shifted interior weights have the copied
limits, their zero support is carried edge by edge, and Lemma~4.2 of \cite{GalashinTNN} evaluates the two
limiting boundary measurements after the zero edges are deleted.

This direct limiting construction agrees with the Proposition~3.4 construction above: both are
continuous extensions of the same dual measurement on the dense interior of $\mathcal C_f$, and the
Grassmannian target is Hausdorff, so the extension is unique.

It follows that
\[
 \overline\Gamma_f(\xi)=
 \bigl(\overline\Meas_f(\xi),\overline{\widehat\Meas}_g(\xi)\bigr)
\]
is continuous.  On the dense interior, Proposition~8.9 of \cite{Galashin} and
Corollary~\ref{cor:imported-shift} identify it with
$(X,\mathcal H_f(X))$.  Every point of the compact image
$\overline\Gamma_f(\mathcal C_f)$ is therefore a limit of points of the graph of $\mathcal H_f$.
Conversely that compact image is closed and contains the graph.  Thus
\begin{equation}\label{eq:closed-graph}
 \overline{\operatorname{Graph}(\mathcal H_f)}
 =\overline\Gamma_f(\mathcal C_f).
\end{equation}
The argument is independent of face codimension; restricting \eqref{eq:closed-graph} to any open
face gives the compatible pair of limits on that face.

\subsection{When the pair descends}

Let $K$ be a closed face of $\mathcal C_f$.  Necessity of
\eqref{eq:fiber-refinement} for a descended map is immediate.  Conversely, if
\eqref{eq:fiber-refinement} holds, assign to
$X=\overline\Meas_f(\xi)$ the common value $\overline{\widehat\Meas}_g(\xi)$.
This is well-defined.  The continuous surjection from compact $K$ to the Hausdorff space
$\overline\Meas_f(K)$ is closed, hence a quotient map, so the descended map is continuous.  This also
proves uniqueness.  Taking $K=\mathcal C_f$ gives the exact criterion for a global extension.

This fiber condition concerns point fibers of the paired measurements. By comparison,
Conjecture~4.10 of \cite{GalashinTNN} concerns whether the images of two open cyclohedron faces coincide
or are disjoint.

\begin{lemma}[Boundary and interior source values are distinct]\label{lem:interior-boundary}
If $\xi\in\mathcal C_f$ is a boundary point and $\theta$ lies in the open chamber, then
$\overline\Meas_f(\xi)\ne\Meas_f(\theta)$.
\end{lemma}

\begin{proof}
Represent the open chamber by Galashin's gauge slice $\Thef$, which $\mathcal C_f$ compactifies, and
suppose $\overline\Meas_f(\xi)=\Meas_f(\theta)$.  Choose $\theta_m\in\Thef$ converging to $\xi$ in
$\mathcal C_f$.  Then $\Meas_f(\theta_m)\to\overline\Meas_f(\xi)=\Meas_f(\theta)$ in $\Critf$.  By
Theorem~\ref{thm:imported-homeo} the inverse $\Meas_f^{-1}\colon\Critf\to\Thef$ is continuous, so
$\theta_m\to\theta$.  Since $\mathcal C_f$ is Hausdorff, $\xi=\theta$, contradicting that $\xi$ lies on
the boundary.
\end{proof}

Since $\Meas_f$ is injective on $\Thef$, condition~\eqref{eq:fiber-refinement} on a closed face $K$ is
therefore a statement about pairs of boundary points of $K$ only.

\subsection{Open strata: a conjecture and two examples}\label{sec:multitube}

On a single open face the fiber question is local to that stratum.  We expect a positive answer.

\begin{conjecture}[Open-stratum descent]\label{conj:open-strata}
Let $f$ be loopless and let $\mathcal T$ be a proper tubing.  Condition~\eqref{eq:fiber-refinement}
holds for any two points of the open face $\mathcal C_{f,\mathcal T}^{\circ}$, the descended map
$\mathcal H_{f,\mathcal T}$ on $\overline\Meas_f(\mathcal C_{f,\mathcal T}^{\circ})$ is continuous, and
these maps are compatible with refinements $\mathcal T\subset\mathcal T'$.
\end{conjecture}

An earlier version of this supplement stated Conjecture~\ref{conj:open-strata} as a theorem.  Its
argument read the logarithmic Grassmann-necklace ratios of the induced boundary permutation $h$ of a face
as the gradient of a face potential, took that potential to be convex with a kernel independent of the
point and made of gauges, and concluded as in the injectivity proof of the companion paper.  The two
exact examples below show that both steps fail as stated.  In both, the conclusion of the conjecture
still holds.

Write a one-tube face in its ordered-real chart as $\theta_p=\varepsilon u_p$ for $p$ in the tube $T$ and
$\theta_p=y_p$ otherwise, and read necklace ratios through the untwisted recovery formula of the
companion paper, $\rho_x=\Delta_{I_{s_x}}/\Delta_{I_{s_x+1}}$ with $s_x=\bar h^{-1}(x)$
\cite[Rem.~10]{GuetzGradient}.  In the interior, $\log|\rho_x|$ is the $x$-th entry of $B\ell$, where
$\ell_e=\log\sin\delta_e$ \cite[Prop.~9]{GuetzGradient}.

\begin{remark}[The kernel moves]\label{ex:moving-kernel}
Let $f=(3,6,5,7,9)$, so $n=5$, $k=3$ and the directed crossing edges are
$1\to2$, $2\to3$, $2\to4$, $3\to1$, $4\to5$, $5\to2$.  Take the full tube $T=\{1,2,3,4,5\}$ with slopes
$u=(0,a,b,c,1)$, $0<a<b<c<1$.  The leading source point lies in the open positroid cell of $f$ itself,
and its necklace ratios at the free labels $2,3,4$ are
\[
 \frac{a(1-a)}{(b-a)(c-a)},\qquad \frac{b-a}{b},\qquad \frac{c-a}{1-c}.
\]
Their logarithms agree with the free entries of $B\log|c|$ for $c_{p\to q}=u_q-u_p$.  The edges $3\to1$ and $5\to2$, however, are
wrapped: their angles tend to $\pi$, not to $0$, so in the face potential they carry the weight
$-1/|u_q-u_p|$, not $+1/|u_q-u_p|$.  At $(a,b,c)=(\tfrac14,\tfrac12,\tfrac34)$ the Jacobian of the three
logarithms is
\[
 J=\begin{pmatrix}26/3&-4&-2\\-4&2&0\\-2&0&6\end{pmatrix},
\]
of rank two, while the positive weighted Laplacian is $J+\operatorname{diag}(8/3,4,0)$, of rank three.
For all $(a,b,c)$ the kernel of $J$ is spanned by $\bigl(1,\,b/a,\,(1-c)/(1-a)\bigr)$, which moves with the
point.  Both the source and the shifted target are constant along this direction field: both factor
through $b/a$ and $(1-c)/(1-a)$.  So fiber refinement holds on this face, but not for the stated reason.
\end{remark}

\begin{remark}[Labels move under reduction]\label{ex:label-transport}
Let $f=(4,6,5,7,8)$, the tube $T=\{1,2,3,4\}$ with slopes $(0,1,a,b)$, $1<a<b$, and $\theta_5=\pi/2$.  The
leading source coordinates are supported on $124,134,145,234,245$ and proportional to
$(b-1,1,1,b,b)$.  The induced permutation is $h=(3,6,5,9,7)$; its crossing graph is the triangle
$1\to2\to3\to1$ and $4$ is a coloop.  The third necklace ratio of $h$ is $(b-1)/b$.  Reading the edge
weights with the labels of $f$ gives $(a-1)/a$ instead; at $(a,b)=(2,3)$ these are $2/3$ and $1/2$.  The
third ratio of $h$ involves the slope $b$ of label $4$ of $f$, not the slope $a$ of label $3$, so an
argument of this kind must transport labels and edge weights through the reduction.  Here source and target depend on $b$
alone, and refinement again holds.
\end{remark}

The examples leave Conjecture~\ref{conj:open-strata} open; neither contradicts it.  For connected
cells with $n=5$ it follows, with refinement on all of $\mathcal C_f$, from
Theorem~\ref{thm:boundary-main} for the top cells and from Proposition~\ref{prop:finite-n5-compactification}
for the others.  One possible repair replaces the fixed transverse slice by local
potentials of the form $\sum_i d_i\log d_i-s\log s$ in positive gaps $d_i$ with span $s=\sum_i d_i$, which
are convex with the scaling direction as kernel; we do not pursue it here.

\subsection{Top cells}

For $f=f_{k,n}$, Theorems~1.5 and~5.23 of \cite{GalashinTNN} give a factorization
\[
 \mathcal C_n\xrightarrow{\ \phi\ }\Delta_{2,n}
 \xrightarrow{\ \psi_k\ }\Crit_{k,n}^{\ge0},
\]
where $\phi$ records normalized consecutive side lengths and $\psi_k$ is a
stratification-preserving homeomorphism.  Here $g=f_{k-1,n}$ and its affine dual is
$\widehat g=f_{n-k+1,n}$.  Proposition~3.4 of \cite{Galashin} identifies the dual target with the
alternating orthogonal complement of the ordinary critical measurement for $\widehat g$; for a top
permutation, its angle relabeling is cyclic.\footnote{Using affine lifts can add integer multiples of
$\pi$ to individual angles.  The side-length map is expressed in the doubled points
$e^{2i\theta_j}$, so $e^{2i(\theta_j+\pi)}=e^{2i\theta_j}$ and these additions disappear.}
It therefore only cyclically relabels the coordinates of
$\phi(\xi)$.  Applying the same hypersimplex theorem at rank $n-k+1$, followed by alternating orthogonal
complement, shows that $\overline{\widehat\Meas}_g$ factors through $\phi$ as well.

Thus every source fiber is contained in a shifted-target fiber, proving
\eqref{eq:fiber-refinement} on all of $\mathcal C_n$.  The descended map is a composition of the two
hypersimplex homeomorphisms, a cyclic coordinate relabeling, and alternating orthogonal complement; it is
therefore a homeomorphism and restricts to $\mathcal H_{f_{k,n}}$ on the interior.  This proves
Theorem~\ref{thm:boundary-main}.

\section{Exact finite atlases}\label{sec:finite-atlas}

One elementary fact enters the $n=5$ proof.

\begin{lemma}[Cyclic quadrilaterals]\label{lem:cyclic-quadrilateral}
Let $\Delta=\{g\in(0,\pi)^4:g_0+g_1+g_2+g_3=\pi\}$.  The map
$g\mapsto[\sin g_0:\sin g_1:\sin g_2:\sin g_3]$ is injective on $\Delta$, and on $\Delta$ each $\sin g_i$
is smaller than the sum of the other three.
\end{lemma}

\begin{proof}
Put points $P_0,\dots,P_3$ on a circle of diameter one so that the arc from $P_i$ to $P_{i+1}$ (indices
mod $4$) has central angle $2g_i$.  They span a convex inscribed quadrilateral with sides
$|P_iP_{i+1}|=\sin g_i$.  A convex cyclic quadrilateral with sides $a,b,c,d$ in cyclic order is
determined up to congruence: its opposite angles are supplementary, so computing the diagonal that
separates the angles $\beta$ (between $a$ and $b$) and $\pi-\beta$ (between $c$ and $d$) in two ways gives
$\cos\beta=(a^2+b^2-c^2-d^2)/(2(ab+cd))$, and then both triangles on that diagonal are determined.
Proportional sides therefore give similar quadrilaterals, and similar inscribed quadrilaterals cut their
circumcircles into arcs with the same central angles.  So $[\sin g_0:\dots:\sin g_3]$ determines $g$.
For the inequality, $\sin(x+y)=\sin x\cos y+\cos x\sin y<\sin x+\sin y$ when $x,y>0$ and $x+y<\pi$; hence
$\sin g_0=\sin(g_1+g_2+g_3)<\sin g_1+\sin g_2+\sin g_3$, and likewise for each index.
\end{proof}

\begin{proposition}[The full connected non-top compactification at $n=5$]
\label{prop:finite-n5-compactification}
Let $f$ be a connected loopless non-top bounded affine permutation with $n=5$.  For all
$\xi,\xi'\in\mathcal C_f$,
\[
 \overline\Meas_f(\xi)=\overline\Meas_f(\xi')
 \quad\Longrightarrow\quad
 \overline{\widehat\Meas}_{f^\downarrow}(\xi)
 =\overline{\widehat\Meas}_{f^\downarrow}(\xi').
\]
Thus the critical shift descends continuously on all of
$\overline\Meas_f(\mathcal C_f)$.  This is an exact characteristic-zero finite theorem; no uniform claim
in $n$ is made.
\end{proposition}

\begin{proof}
The certificate enumerator lists tube classes using the minimal affine shift
$h(p,q)=\min\{d:p\le q+dn\}$; convexity forces every comparable pair in a proper tube to occur at this
minimal shift, which makes the enumeration finite and exhaustive.  Across the ten connected non-top
cells at $n=5$ (all smaller connected cells are top cells), the boundary has $1{,}260$ vertices, $2{,}520$
edges, $1{,}575$ two-faces and $315$ facets, $5{,}670$ open faces in all.

\emph{Face maps.}  On an open face the labels of each tube collapse at rate $\varepsilon^{d}$, $d$ the depth of
the tube.  If some tube contains every residue (a \emph{full root}), all angles tend to one value, and the
atoms of each tube (its maximal subtubes and remaining labels) sit at relative positions
$0,u_1,\dots,u_{m-2},1$ compatible with the affine poset.  Otherwise (a \emph{cyclic root}) the root
atoms have angles modulo $\pi$, possibly coincident for incomparable atoms.  Locally choose lifts
relative to one atom with finite $s_A=\tan(\theta_A/2)$.  Changing a lift by $\pi$ changes sine
signs only, so absolute coordinate ratios are unchanged.  The tubes inside them are as before.  We use the trigonometric critical curve itself, column
$r$ equal to $\varepsilon_r\prod_{p\in I_r\setminus r}\sin(t-\theta_p)$, and for the target the alternating
complement of Proposition~3.4 of \cite{Galashin}.  The lowest nonzero $\varepsilon$-coefficients of the
Pl\"ucker coordinates are then exact polynomials in the $u$'s and $s$'s divided by powers of $1+s_A^2$,
and after division by the greatest common factor of each side they give $\overline\Meas_f$ and
$\overline{\widehat\Meas}_{f^\downarrow}$ on the face: the continuous compactified maps and these nonzero
reduced representatives agree on the dense set where the common factor is nonzero, hence by density
everywhere on the face, even at common zeros.
In every tube the two atoms placed at $0$ and $1$ are comparable, so these charts cover the open face.
Every irreducible factor of a reduced coordinate is a difference of the positions of two comparable atoms
of one tube, one of $s_A$, $s_A-s_B$, $1+s_As_B$ for root pairs forced apart by the affine order
(pairing with the base for a single variable), or $1+s_A^2$; none vanishes on the open face.
For root atoms $A,B$ use an arc of cost $t$ if some $x\in A$, $y\in B$ satisfy $x<y+tn$ in the affine
order, $t=0,1$.  Thus $\theta_A-\theta_B<t\pi$ in the original lifts.  Shortest path bounds in
opposite directions summing to one put the difference strictly between consecutive multiples of $\pi$.
We check this for every root pair used by a reduced factor and every pair on each quadrilateral facet.
So on each open face the supports of source and target are constant and every supported coordinate has
constant sign in a consistent projective normalization, which we read off at an explicit point of the
face; otherwise we use absolute ratios, as in the recovery equations below.  (Atoms that are not
comparable may coincide inside an open face, and coordinates of the unreduced vectors can vanish there;
this is why the common factor is removed first.)

\emph{Reduction.}  By Lemma~\ref{lem:interior-boundary} and the injectivity of $\Meas_f$ on the interior, it
suffices to compare boundary points.  Points with different source supports are different, so we group
the $5{,}670$ open boundary faces of the ten cells by cell and source support.  There are $255$ groups,
and it suffices to prove that within each group equal sources have equal targets.

\emph{Monomial groups.}  In $240$ groups there are rational exponents $E_{JI}$ and constants $\gamma_J$ with
\[
 \Bigl|\frac{T_J}{T_{J_0}}\Bigr|=\gamma_J\prod_I\Bigl|\frac{S_I}{S_{I_0}}\Bigr|^{E_{JI}}
\]
identically on every face of the group, where $S$ and $T$ are the source and target coordinates.  They are
found by exact linear algebra over $\mathbb Q$ on the irreducible factorizations of the coordinates.  Since a
point of the nonnegative Grassmannian is determined by the absolute ratios of its Pl\"ucker coordinates,
equal sources in such a group have equal targets.

\emph{Six-facet groups.}  Five groups, one in each of the cells $(3,5,6,7,9)$, $(4,5,6,8,7)$,
$(4,5,7,6,8)$, $(4,6,5,7,8)$ and $(5,4,6,7,8)$, consist of six full-root facets.  For each of the
$105$ pairs of faces $(F,F')$ in them, $F=F'$ included, let $J$ be the ideal of the equations
$S_I(x)/S_{I_0}(x)=S_I(y)/S_{I_0}(y)$, with $x$ on $F$, $y$ on $F'$ and denominators cleared, and let
$h$ be the product of the irreducible factors of the reduced source coordinates, which do not vanish on
the open faces.  A Gr\"obner basis computation over
$\mathbb Q$ shows that $1\in J+(1-t\,g\,h)$ for every target equation $g$ of the same form.  So every
complex solution of the source equations with $h\ne0$, and in particular every pair of points of the two
open faces with equal source, has equal target.

\emph{Quadrilateral groups.}  The remaining ten groups, two in each of the same cells, consist of one
cyclic-root facet with four root atoms and the four full-root two-faces obtained from it by adding a
tube that contains every residue.  The complex test of the previous paragraph does not succeed on these
groups, and we argue over $\mathbb R$.  In each group the supported
source coordinates take only four values, constant on four fixed classes of Pl\"ucker indices, and the
following hold identically.
\begin{enumerate}[label=(\roman*),nosep]
\item On the facet the four values are proportional to $\sin g_0,\dots,\sin g_3$, where $g_i\in(0,\pi)$ are
 the gaps between consecutive root atoms on $\mathbb R/\pi\mathbb Z$, so $g_0+g_1+g_2+g_3=\pi$.
\item On each two-face one value is the sum of the other three, and those three are proportional to the
 gaps $u_1,\,u_2-u_1,\,1-u_2$ of the full tube's atoms, $0<u_1<u_2<1$.
\item The four two-faces have four different long classes.
\end{enumerate}
By (i) and Lemma~\ref{lem:cyclic-quadrilateral}, the facet maps injectively into the
region where each value is smaller than the sum of the other three.  By (ii), each two-face maps
injectively into the locus where its long value equals the sum of the others.  By (iii) and positivity,
two such loci for different long classes do not meet, and none meets the facet's image.  So the source map is injective on
the union of the five open faces, and the target is trivially a function of the source there.

This exhausts all pairs of points and proves the proposition.  Items (i)--(iii), the monomial
recoveries and the Gr\"obner certificates are checked by the scripts in \path{boundary_trig_checks/} of
the certificate archive (Remark~\ref{rem:finite-certificate}).  The folder \path{finite_atlas_n5/} of the
same archive holds an earlier computation of this proposition in a Laurent chart related to the angle
coordinates by a complex change of variable.  It agrees on the face counts, but it settled thirty
facet--two-face comparisons and the interior--boundary comparison by the open-strata argument now stated
as Conjecture~\ref{conj:open-strata}, and is superseded by the argument above.
\end{proof}

\begin{proposition}[The one-skeleton at $n=6$]
\label{prop:finite-n6-vertices}
Let $f$ be any connected loopless bounded affine permutation with $n=6$, and let $\xi,\xi'$ lie in the
one-skeleton of $\mathcal C_f$ (its vertices and closed edges).  Then
\[
 \overline\Meas_f(\xi)=\overline\Meas_f(\xi')
 \quad\Longrightarrow\quad
 \overline{\widehat\Meas}_{f^\downarrow}(\xi)
 =\overline{\widehat\Meas}_{f^\downarrow}(\xi').
\]
Moreover every nontrivial source-collision class of maximal-tubing vertices is connected in the graph
whose edges join source-equal maximal tubings sharing a codimension-one tubing face, and every such
connecting one-face is constant under both $\overline\Meas_f$ and $\overline{\widehat\Meas}_{f^\downarrow}$.
\end{proposition}

\begin{proof}
The tube enumerator of Proposition~\ref{prop:finite-n5-compactification} gives $74$ connected cells,
$40{,}416$ maximal-tubing vertices and $101{,}040$ edges.  Source and target are computed in the
trigonometric chart of the proof of Proposition~\ref{prop:finite-n5-compactification}: exact rational
points at the vertices, and exact rational functions of the edge parameter on the edges.

\emph{Vertices and source-equal edges.}  The $1{,}700$ nontrivial source classes of vertices have no
split in the paired target.  Exactly $72{,}168$ edges join two vertices with equal source:
$20{,}208$ with a cyclic root, whose parameter is the gap between the two root atoms, and $51{,}960$ with
a full root.  On every one of them source and target are projectively constant, as identities of
rational functions, and every nontrivial class is connected through them.  Points of these edges have the
source and target of their endpoints.

\emph{The other edges.}  The remaining $28{,}872$ edges all have a full root, and their source is not
constant.  On each, one tube has three atoms and the others two; the position of the free atom ranges over an
open interval, and after removing the common factor every irreducible factor of a source or target
coordinate has no zero in that interval (by comparability, or by exact real root isolation).  So supports
are constant on the open edge.  For each cell:
\begin{enumerate}[label=(\alph*),nosep]
\item no such edge has the source support of a vertex, so its points have source values different from
 those of vertices and of the edges above;
\item grouping these edges by source support gives $2{,}132$ groups.  Edges with the same normalized source
 curve, up to reversing the parameter, have the same normalized target curve; there are $6{,}024$ distinct
 source curves, and the groups carry one, two or three of them in $48$, $276$ and $1{,}808$ cases;
\item each distinct source curve is injective: some ratio of two of its coordinates is strictly monotone,
 since its derivative has no zero in the open interval;
\item any two distinct source curves in one group, $5{,}700$ pairs in all, have disjoint images: for some
 coordinates $I,J$ the sign of $S_I-S_J$ is constant on each open curve, and different on the two.
\end{enumerate}
Signs on an open interval are certified by exact real root isolation.  Together these exhaust all pairs
of points of the one-skeleton.

The folder \path{finite_atlas_n6_one_skeleton/} of the certificate archive holds an earlier computation
by a different exact engine, which reproduces the vertex classes and the constancy of the $51{,}960$
full-root source-equal edges.  Its treatment of the $20{,}208$ cyclic-root edges rested on the gauge
argument withdrawn in Section~\ref{sec:multitube}; the direct computation above replaces it.
\end{proof}

\section{A partition-independent sharp modulus for the dense five-cell}
\label{sec:dense-five-modulus}

The cyclewise sandwich of \cite[Cor.~20]{GuetzGradient} uses one winding-one partition, and the
partition-free sandwich of \cite[Cor.~23]{GuetzGradient} has the uniform constant $\tfrac13\tan\eta$,
attained on a directed triangle.  On the dense cyclic five-cell the entire Hessian can instead be optimized
at once.
Index the five angular gaps cyclically and put
\[
 \Delta_\eta
 =\left\{\alpha\in\R^5:
   \alpha_i\geq\eta,\ \sum_{i\in\Z/5\Z}\alpha_i=\pi\right\},
 \qquad 0<\eta<\frac{\pi}{5}.
\]
The crossing graph is \(K_5\).  Its ten crossing angles, in cyclic indexing,
are
\[
 \delta_{i,i+1}=\alpha_i,\qquad
 \delta_{i,i+2}=\alpha_i+\alpha_{i+1}
 \qquad(i\in\Z/5\Z).
\]
For any choice of orientations let \(b_e\) be the corresponding incidence
columns, and define
\begin{equation}\label{eq:dense-five-hessian}
 H_5(\alpha)=\sum_{e\in E(K_5)}\cot(\delta_e)b_eb_e^{\mathsf T},
 \qquad
 L_5=\sum_{e\in E(K_5)}b_eb_e^{\mathsf T}=5I-J.
\end{equation}
Thus \(H_5\) is the full Hessian from \eqref{eq:hessian}; no cycle
decomposition occurs in its definition.

For \(x=\tan\eta\), set
\[
 \mathcal A=x(x^2-1)(x^2-3),\qquad
 \mathcal B=x^6+5x^2-10,\qquad
 \mathcal C=4x^5-22x^3+30x
\]
and
\begin{equation}\label{eq:dense-five-mu}
 \mu_5^\star(\eta)
 =\frac{-\mathcal B-
 \sqrt{\mathcal B^2-4\mathcal A\mathcal C}}{10\mathcal A}.
\end{equation}

\begin{theorem}[Sharp dense-five full-Hessian modulus]
\label{thm:dense-five-modulus}
For every \(\alpha\in\Delta_\eta\),
\begin{equation}\label{eq:dense-five-bound}
 H_5(\alpha)\succeq\mu_5^\star(\eta)L_5.
\end{equation}
The constant is best possible.  The restriction of
\(H_5(\alpha)-\mu_5^\star(\eta)L_5\) to
\(\mathbf1^\perp\) has nonzero kernel exactly when \(\alpha\) is one of the
five cyclic rotations of
\begin{equation}\label{eq:dense-five-extremizers}
 (\eta,\eta,\eta,\eta,\pi-4\eta).
\end{equation}
At each such point that quotient kernel is one-dimensional.
\end{theorem}

We give the proof in a form that separates its elementary reduction from the
exact computer-assisted sign certificates.

\begin{lemma}[Vertex branch and monotonicity]
\label{lem:dense-five-vertex}
At a cyclic rotation of
\((a,a,a,a,\pi-4a)\), \(0<a<\pi/5\), the least eigenvalue of
\(H_5\) relative to \(L_5\) is \(\mu_5^\star(a)\), and it is simple.
Moreover \(a\mapsto\mu_5^\star(a)\) is strictly increasing.
\end{lemma}

\begin{proof}
Write \(x=\tan a\) and \(\lambda=5\mu_5^\star(a)\).  Exact reduction of the
quotient characteristic polynomial at the vertex gives two quadratic
factors.  The factor containing \(\lambda\) is
\[
 q_2(\lambda)
 =x(x^2-1)(x^2-3)\lambda^2
 +(x^6+5x^2-10)\lambda
 +(4x^5-22x^3+30x),
\]
while the other is
\[
 q_1(\lambda)
 =2x^2(3-x^2)\lambda^2
 -x(3x^4-10x^2+35)\lambda+5(9-x^4).
\]
On \(0<x<\tan(\pi/5)\), the root selected by
\eqref{eq:dense-five-mu} is the smaller root of \(q_2\).  The identities
\[
 q_2(3/x)=\frac{(x^2-1)(7x^4-6x^2+3)}x<0,
 \qquad q_1(3/x)=-2(7x^4-6x^2+3)<0
\]
and, modulo \(q_2(\lambda)=0\),
\[
 q_1(\lambda)
 =-\frac{(x^2-3)(\lambda x-3)(x^4-10x^2+5)}{x^2-1}>0
\]
place \(\lambda\) strictly below both roots of \(q_1\).  Hence it is the
least quotient eigenvalue and is simple.

For monotonicity put
\[
 r=\tan^2a,\qquad s=\frac{\mu_5^\star(a)}{\tan a},
 \qquad r_0=\tan^2(\pi/5)=5-2\sqrt5.
\]
The smaller root satisfies
\begin{equation}\label{eq:dense-five-q}
 q(r,s):=
 25r(r-1)(r-3)s^2+5(r^3+5r-10)s+4r^2-22r+30=0.
\end{equation}
With
\[
 \ell(r)=\frac35+\frac25r,\qquad
 u(r)=\frac35+\frac25r+\frac7{25}r^2+\frac9{50}r^3
\]
one has
\begin{equation}\label{eq:dense-five-bracket}
 \ell(r)<s(r)<u(r)<1\qquad(0<r<r_0).
\end{equation}
Indeed \(q\) decreases in \(s\) on the indicated rectangle, and
\[
 q(r,\ell(r))=2r^2(2r^3-r^2-12r+7)>0,\qquad
 q(r,u(r))=\frac{r^3}{100}U(r)<0,
\]
where
\[
 U(r)=81r^6-72r^5-209r^4-278r^3-1352r^2+190r-80.
\]
In addition, for \(c_0=(2+\sqrt5)/5\),
\[
 q(r,c_0)=(11+5\sqrt5)(r-2)(r-r_0)^2<0,
\]
so the smaller root satisfies \(3/5<s(r)<c_0\).
Implicit differentiation gives
\[
 \frac{d\mu_5^\star}{dr}
 =\frac{s+2rs'}{2\sqrt r},\qquad
 s+2rs'=\frac{N(r,s)}{q_s(r,s)},
\]
where
\[
 N(r,s)=100r^2(2-r)s^2-25(r^3+r+2)s+4r(11-4r).
\]
The quadratic \(N\) is convex in \(s\), \(q_s<0\) at the smaller root, and
exact Bernstein expansion after \(r=r_0z\) gives
\[
 N(r,3/5)<0,\qquad
 N\!\left(r,\frac{2+\sqrt5}{5}\right)<0
 \qquad(0<z<1).
\]
The same expansion verifies \eqref{eq:dense-five-bracket}; all coefficient
signs lie in \(\mathbb Q(\sqrt5)\) and are decided by rational square
comparisons.  Since \(3/5<s<(2+\sqrt5)/5\), it follows that \(N<0\) and
\(d\mu_5^\star/dr>0\).
\end{proof}

\begin{lemma}[Exact transfer certificates]
\label{lem:dense-five-transfers}
Fix \(a\in(0,\pi/5)\), and put
\[
 A_a(\alpha)=H_5(\alpha)-\mu_5^\star(a)L_5.
\]
Suppose that at each endpoint the form \(A_a\), restricted to
\(\mathbf1^\perp\), is either positive definite or positive semidefinite with a
one-dimensional kernel.  Then \(A_a\) is positive definite on \(\mathbf1^\perp\) at every
interior point of either of the following fixed-sum transfers:
\begin{align}
 (a,b,a,d,e)&\longleftrightarrow(a,a,b,d,e),
 &2a+b+d+e&=\pi,\quad b>a,\ d,e\geq a,
 \label{eq:dense-five-adjacent-transfer}\\
 (a,a,a,\pi-4a,a)&\longleftrightarrow
 (a,\pi-4a,a,a,a).
 \label{eq:dense-five-separated-transfer}
\end{align}
\end{lemma}

\begin{proof}
Every crossing sine is positive.  Hence a grounded cofactor of \(A_a\) has
the same sign as the pole-free Matrix--Tree expression
\begin{equation}\label{eq:dense-five-tree}
 F_a(\alpha)
 =\sum_{T}
 \prod_{e\in T}
   \bigl(\cos\delta_e-\mu_5^\star(a)\sin\delta_e\bigr)
 \prod_{e\notin T}\sin\delta_e,
\end{equation}
where \(T\) runs over the \(5^{5-2}=125\) spanning trees of \(K_5\).
The projective fixed-sum coordinate makes \(F_a\) a quartic on
\eqref{eq:dense-five-adjacent-transfer} and a sextic on
\eqref{eq:dense-five-separated-transfer}.  It therefore suffices to prove
positivity of the interior Bernstein controls; the endpoint values of
\(F_a\) are nonnegative because the endpoint forms are positive semidefinite.

For the adjacent transfer, normalize all cotangents by \(C_a=\cot a\), put
\[
 r=\tan^2a,\qquad B_c=\frac{\cot b}{C_a},\qquad
 D_c=\frac{\cot d}{C_a},\qquad
 \operatorname{comb}(X,Y)=\frac{XY-r}{X+Y},
\]
and row-clear the grounded matrix \(M\) of \(A_a/C_a\).  The exact identity
\[
 K(x)=\operatorname{diag}(d(x))M(x)
\]
has \(K\) affine in the projective coordinate \(x\) and every entry of
\(d(x)\) positive on the physical interval.  The only nonsquared factors in
the common denominator have fixed positive sign; the nonobvious one is
\[
 C_a^2(B_c+D_c+B_cD_c-r)
 =(\cot b+\cot d)(\cot a+\cot(b+d))>0,
\]
while \(1+B_c>0\) because \(a+b<\pi\), and the remaining linear factor is a
positive multiple of \(\sin(2a+b)\).

Reducing the three interior quartic controls modulo
\eqref{eq:dense-five-q} makes each affine in \(s\).  Evaluation at the two
brackets in \eqref{eq:dense-five-bracket}, followed by the exact rational
parametrization of the physical \((b,d,e)\)-triangle, gives six polynomials
in \((\xi,\nu,z)\in[0,1]^3\).  Their multidegrees and coefficient counts are
\[
\begin{array}{c|c|c}
 \text{control envelope}&\text{multidegree in }(\xi,\nu,z)
   &\text{number of controls}\\ \hline
 1,\mathrm{low}&(11,4,33)&2040\\
 1,\mathrm{high}&(11,4,35)&2160\\
 2,\mathrm{low}&(12,4,36)&2405\\
 2,\mathrm{high}&(12,4,38)&2535\\
 3,\mathrm{low}&(11,4,33)&2040\\
 3,\mathrm{high}&(11,4,35)&2160
\end{array}
\]
Exact de Casteljau subdivision at \(\xi=1/5\) makes every coefficient in
both boxes nonnegative, with strict support on every physical boundary
face.  Since the face \(\xi=1\) is precisely the trivial transfer, all three
interior controls are strictly positive for every nontrivial transfer.

For the separated transfer use \(h=\tan(a/2)\) and
\(\ell=\tan((\pi-4a)/2)\).  The circle relation
\[
 h^4-6h^2+1+(4h^3-4h)\ell=0
\]
eliminates \(\ell\) from the 125-tree expression
\eqref{eq:dense-five-tree}.  Reduction modulo
\eqref{eq:dense-five-q} leaves three affine-in-\(s\) remainders.  At the
lower and upper brackets their desired signs are univariate Bernstein
certificates of degrees
\[
 (9,11),\qquad(11,13),\qquad(12,14),
\]
respectively.  Every coefficient is strictly positive.  Reflection of the
five-cycle reverses the sextic control sequence, so the remaining two
interior controls are positive as well.

Thus the grounded determinant is positive throughout either open transfer.
The four quotient eigenvalues of \(A_a\) depend continuously on the transfer
parameter, and none of them vanishes on the open interval, since their product
is a positive multiple of the grounded determinant.  So it suffices to show
that all four are positive near one endpoint.  By hypothesis there are two
alternatives there.  If the endpoint form is positive definite on
\(\mathbf1^\perp\), all four eigenvalues are positive at the endpoint and hence
nearby.  If it is positive semidefinite with a one-dimensional kernel, three
eigenvalues are positive at the endpoint and stay positive nearby, while the
fourth tends to zero; because the determinant is positive on the open
interval, the fourth eigenvalue is positive there as well.  Hence the form is
positive definite on \(\mathbf1^\perp\) throughout the open transfer.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dense-five-modulus}]
First fix the actual minimum
\[
 a=\min_i\alpha_i,\qquad
 S(\alpha)=\{i:\alpha_i>a\},\qquad p=\lvert S(\alpha)\rvert.
\]
When \(a<\pi/5\), one has \(1\leq p\leq4\).  We argue by induction on \(p\)
that
\begin{equation}\label{eq:dense-five-actual-minimum}
 H_5(\alpha)-\mu_5^\star(a)L_5\succeq0
 \quad\text{on }\mathbf1^\perp,
\end{equation}
with positive definiteness unless \(p=1\).  The case \(p=1\) is the vertex
statement of Lemma~\ref{lem:dense-five-vertex}.

For \(p=2\), the two positive slacks are adjacent or separated.  In the
adjacent case rotate so that a minimum gap immediately precedes them and use
\eqref{eq:dense-five-adjacent-transfer}; in the separated case all other
gaps equal \(a\), so cyclic symmetry gives
\eqref{eq:dense-five-separated-transfer}.  If \(p\geq3\), the positive
support in the five-cycle contains a pair of consecutive positive positions
immediately preceded by a zero: the independence number of \(C_5\) is two,
and a maximal positive run begins after a zero.  After rotation this is
again \eqref{eq:dense-five-adjacent-transfer}.  In every case the original
point lies in the open transfer and each endpoint has \(p-1\) positive
slacks.  By the induction hypothesis each endpoint form is, on
\(\mathbf1^\perp\), positive definite when \(p-1\geq2\), and positive
semidefinite with a one-dimensional kernel when \(p-1=1\), by
Lemma~\ref{lem:dense-five-vertex} (at a vertex the least eigenvalue of \(H_5\)
relative to \(L_5\) is \(\mu_5^\star(a)\), and it is simple).  These are the two alternatives of
Lemma~\ref{lem:dense-five-transfers}, which proves positive definiteness at the
original point.  This closes the induction.  The finite support assertion
has also been exhaustively checked on all thirty nonempty proper subsets of
the five-cycle.

Now \(a\geq\eta\), and Lemma~\ref{lem:dense-five-vertex} gives
\[
 H_5(\alpha)-\mu_5^\star(\eta)L_5
 =
 \bigl(H_5(\alpha)-\mu_5^\star(a)L_5\bigr)
 +\bigl(\mu_5^\star(a)-\mu_5^\star(\eta)\bigr)L_5
 \succeq0.
\]
If \(a=\pi/5\), the gap vector is uniform and the same conclusion follows
by taking \(a\uparrow\pi/5\) in
\eqref{eq:dense-five-actual-minimum}.  If \(a>\eta\), the second summand is
positive definite on \(\mathbf1^\perp\).  If \(a=\eta\) and \(p\geq2\), the
first summand is positive definite by the induction.  Equality can
therefore occur exactly when \(a=\eta\) and \(p=1\), which gives the five
rotations in \eqref{eq:dense-five-extremizers}; simplicity follows from
Lemma~\ref{lem:dense-five-vertex}.
\end{proof}

\begin{corollary}[Dense-five inverse stability]
\label{cor:dense-five-stability}
On the component-shift quotient of the dense five-cell margin chamber,
\[
 \|[\theta]-[\theta']\|_{\rm quot}
 \leq
 \frac{\|G_5(\theta)-G_5(\theta')\|_2}
 {5\mu_5^\star(\eta)}.
\]
Here \(G_5\) is the logarithmic necklace-gradient map and the target norm is
the Euclidean norm in those explicit coordinates.
\end{corollary}

\begin{proof}
The gap simplex is convex.  Integrate
\eqref{eq:dense-five-bound} along the segment between the minimum-norm
representatives of the two quotient classes.  Since
\(L_5=5I-J\) acts as \(5I\) on \(\mathbf1^\perp\), the gradient is strongly
monotone there with constant \(5\mu_5^\star(\eta)\).  Cauchy--Schwarz gives
the displayed estimate.
\end{proof}

\begin{remark}[Certificate archive and scope]
\label{rem:dense-five-certificate}
The proof of Lemma~\ref{lem:dense-five-transfers} is computer-assisted but
exact.  The certificate archive
\CertDOI, in \path{dense_five_modulus/},
contains the convention oracle, the \(\mathbb Q(\sqrt5)\) tensor-Bernstein arrays,
the Wolfram construction gate, a byte-reproducible Singular regeneration of
the separated 125-tree controls, exact FLINT/SymPy sign and identity checks,
and the thirty-pattern support gate.  No sampled sign enters the proof.

Theorem~\ref{thm:dense-five-modulus} concerns this dense \(n=5\) Hessian and
this Euclidean angular quotient only.  It neither asserts the corresponding
vertex-minimization theorem for arbitrary \(n\) or arbitrary loopless cells,
nor supplies a raw-Pl\"ucker or intrinsic-Grassmannian metric bound.  It is a
quantitative strengthening on one cell, not an additional premise in the
proof of the homeomorphism theorem \cite[Thm.~1]{GuetzGradient}.
\end{remark}

\appendix
\section{The certificate archive}\label{app:archive}
The certificate archive \CertDOI{} has SHA-256
\begin{center}\small\CertSHA\end{center}
\noindent Its folder \path{boundary_trig_checks/}
computes every face map in the trigonometric chart and carries the proofs of
Propositions~\ref{prop:finite-n5-compactification} and~\ref{prop:finite-n6-vertices} and the check of
the two examples of Section~\ref{sec:multitube}; it imports only the tube enumerator from
\path{finite_atlas_n5/}.  No floating-point value enters either proof except to choose which sign to
read at an explicit point.  The folders \path{finite_atlas_n5/} and \path{finite_atlas_n6_one_skeleton/}
hold the earlier computations by a separate exact engine (in \path{engine/} and \path{common/}), with
their negative controls; in full mode \path{replay.py} regenerates and compares their stored outputs.
The folder \path{dense_five_modulus/} holds the certificates of Section~\ref{sec:dense-five-modulus}
(Remark~\ref{rem:dense-five-certificate}); its Wolfram construction check is skipped when that kernel is
unavailable.

\section*{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems. The proofs, text,
software and other artifacts of this program were primarily generated by AI coding harnesses (OpenAI
Codex and Anthropic Claude Code) operating adversarially: results were reviewed in multi-model audits,
each system checking work produced by the other. The author designed and directed the research program.
\par
The decision to circulate this document is the author's; the mathematics itself awaits external
verification. Accordingly, the results are offered as \emph{proof candidates pending external review},
and no claim in this document should be treated as established until that review has occurred.

\medskip\noindent{\small Preprint DOI (all versions): \PaperDOI. Version 3: the formula for $\delta_e$ in Theorem~\ref{thm:imported-homeo} now covers edges with $p>q$.\par}

\end{document}